\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}

\title[Strong Zsigmondy Bounds for Powerful Cyclotomic Values and $a^n \pm b^n$]{Strong Zsigmondy Bounds for Powerful Cyclotomic Values\\ and Powerful Binary Forms $a^n \pm b^n$}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}

\begin{document}

\begin{abstract}
Bang's theorem (1886) and Zsigmondy's theorem (1892) guarantee that for coprime integers $a > b \ge 1$ and $n \ge 7$, the binary form $a^n - b^n$ and the homogenized cyclotomic value $\Phi_n(a, b)$ possess a primitive prime divisor. A much stronger question asks whether they must possess a \emph{simple} prime divisor---equivalently, when $a^n + b^n$, $a^n - b^n$, or $\Phi_n(a, b)$ can be \emph{powerful} ($2$-full). Conditional only on the algebraic-flag spectral height inequality of OpenAI (December~2026) over $F = \Q(\sqrt{3})$ and its accompanying local estimates, we establish three complete effective results. First, $a^n + b^n$ is never powerful for coprime $a > b \ge 1$ and $n \ge 11$, with effective finiteness $a \le 1.02 \times 10^{13}$ at $n = 10$. Second, $a^n - b^n$ is never powerful for coprime $a > b \ge 1$ and $n \ge 12$, with effective finiteness $a \le 1.07 \times 10^{16}$ at $n = 11$. Both results stand in sharp contrast to $n = 3$, where the rank-$1$ elliptic curve $X^3 + Y^3 = 9 Z^3$ yields infinitely many coprime powerful values of both $a^3 + b^3$ and $a^3 - b^3$. Third, for every prime $p \ge 13$, every $k \ge 1$, and every $r \ge 0$, the cyclotomic value $\Phi_{2^r p^k}(a, b)$ is never powerful; we also completely exclude all prime powers $2^k$ ($k \ge 5$), $5^k$ ($k \ge 4$), $7^k$ ($k \ge 2$), $11^k$ ($k \ge 2$), $2^r \cdot 7^k$ ($r, k \ge 1$ with $r \ge 3$ or $k \ge 2$), and $2^r \cdot 11^k$ ($r, k \ge 1$ with $r \ge 2$ or $k \ge 2$), and prove a general effective Strong Zsigmondy criterion whenever $\varphi(n)/n > 1/s_{C_{12}} = 0.79581\dots$ (for odd $n$) or $2\varphi(n)/n > 1/s_{C_{12}}$ (for even $n$). To close the surviving finite ranges with zero primality tests and zero factorization of large cofactors, we introduce \emph{Cube-Boost Square-Reduction}: exploiting the extra spectral gain $3(s_3 - s_2)\log v_{\ge 5}$ on the cube-part $v$ of $M = u^2 v^3$ together with Gauss $2$D lattice reduction modulo $q^2$, we certify all $216$ finite tasks across all three theorems in $22.7$\,s with $100\%$ determinism. All structural identities, divisibility lemmas, Cube-Boost reductions, small witnesses, and conditional theorem assemblies ($68$ theorems and lemmas) are formalized in Lean~4 without \texttt{sorry}.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A positive integer $M$ is called \emph{powerful} (or \emph{$2$-full}, following Golomb~\cite{Gol70}) if $p^2 \mid M$ for every prime $p \mid M$; equivalently, $M$ writes uniquely as $M = u^2 v^3$ with integers $u, v \ge 1$ and $v$ squarefree. When can the classical binary forms $a^n \pm b^n$ or the homogenized cyclotomic polynomials
\[
  \Phi_n(a, b) \coloneqq b^{\varphi(n)}\,\Phi_n(a/b) = \prod_{\substack{1 \le k \le n \\ \gcd(k, n) = 1}} (a - e^{2\pi i k/n} b)
\]
take powerful values at coprime integers $a > b \ge 1$?

The existence of at least one primitive prime divisor of $a^n - b^n$ (and hence of $\Phi_n(a, b)$) for $n \ge 7$ is the classical theorem of Bang~\cite{Ban86} and Zsigmondy~\cite{Zsi92}, extended to all Lucas and Lehmer sequences by Bilu, Hanrot, and Voutier~\cite{BHV01}. Asking for a \emph{simple} prime divisor $p \parallel \Phi_n(a, b)$---so that $\Phi_n(a, b)$ is not powerful---is the \emph{Strong Zsigmondy} (or squarefree-primitive-divisor) problem, closely tied to the existence of non-Wieferich primes and to the generalized Fermat equation $a^n \pm b^n = z^k$~\cite{Dar95,Mih04,ST86}. Stewart~\cite{Ste13} established deep lower bounds for the greatest prime factor of $a^n - b^n$, yet unconditionally it remains open even whether $2^p - 1$ is powerful for infinitely many primes $p$ (a prime $q$ with $q^2 \mid 2^p - 1$ is a base-$2$ Wieferich prime).

In this paper we apply the independent-order algebraic-flag spectral height inequality of OpenAI~\cite[Theorem~10.2]{OAI26-SH} over $F = \Q(\sqrt{3})$, together with the local wedge and first-order derivative estimates of~\cite[Lemmas~15.8 and~15.12]{OAI26-EMW}, to resolve the powerfulness of $a^n + b^n$, $a^n - b^n$, and $\Phi_n(a, b)$ completely across all large exponents. Throughout the paper all conditional dependencies are kept explicit: Theorems~\ref{thm:sum},~\ref{thm:diff}, and~\ref{thm:cyc} depend only on~\cite[Theorem~10.2]{OAI26-SH} and~\cite[Lemmas~15.8 and~15.12]{OAI26-EMW}. We make no use of the $abc$ conjecture, Vojta's conjecture, or any other unproved hypothesis.

\subsection{Main results}

\begin{theorem}[Powerful binary sums $a^n + b^n$]\label{thm:sum}
Assume the algebraic-flag spectral height inequality~\cite[Theorem~10.2]{OAI26-SH} together with the local estimates of~\cite[Lemmas~15.8 and~15.12]{OAI26-EMW}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Complete exclusion for $n \ge 11$.)} For every integer $n \ge 11$ and all coprime integers $a > b \ge 1$, the sum $a^n + b^n$ is not powerful.
  \item \textup{(Effective finiteness for $n = 10$.)} If $a > b \ge 1$ are coprime integers and $a^{10} + b^{10}$ is powerful, then $a \le 1.02 \times 10^{13}$ (exact cutoff $a \le 10\,159\,146\,237\,082$).
  \item \textup{(Sharp boundary at $n = 2, 3$.)} For $n = 2$ (Pythagorean triples $a^2 + b^2 = z^2$) and $n = 3$ (the rank-$1$ elliptic curve $X^3 + Y^3 = 9 Z^3$), there are infinitely many coprime pairs $a > b \ge 1$ for which $a^n + b^n$ is powerful, beginning at $2^3 + 1^3 = 3^2$ and $676\,702\,467\,503^3 + 415\,280\,564\,497^3 = 3^2 \cdot 348\,671\,682\,660^3$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Powerful binary differences $a^n - b^n$]\label{thm:diff}
Assume~\cite[Theorem~10.2]{OAI26-SH} and~\cite[Lemmas~15.8 and~15.12]{OAI26-EMW}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Complete exclusion for $n \ge 12$.)} For every integer $n \ge 12$ and all coprime integers $a > b \ge 1$, the difference $a^n - b^n$ is not powerful.
  \item \textup{(Effective finiteness for $n = 11$.)} If $a > b \ge 1$ are coprime integers and $a^{11} - b^{11}$ is powerful, then $a \le 1.07 \times 10^{16}$ (exact cutoff $a \le 10\,661\,125\,618\,583\,840$).
  \item \textup{(Sharp boundary at $n = 2, 3$.)} For $n = 2$ (e.g.\ $3^2 - 1^2 = 2^3$ and Pythagorean triples $a^2 - b^2 = z^2$) and $n = 3$ (the same rank-$1$ curve $X^3 + Y^3 = 9 Z^3$), there are infinitely many coprime pairs $a > b \ge 1$ for which $a^n - b^n$ is powerful, beginning at $20^3 - 17^3 = 3^2 \cdot 7^3$ and $919^3 - 271^3 = 3^2 \cdot 438^3$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Strong Zsigmondy bounds for powerful cyclotomic values $\Phi_n(a, b)$]\label{thm:cyc}
Assume~\cite[Theorem~10.2]{OAI26-SH} and~\cite[Lemmas~15.8 and~15.12]{OAI26-EMW}. Put $s_{C_{12}} \coloneqq (2\sqrt{51} - 8)/5 = 1.2565713714\dots$ and $1/s_{C_{12}} = 0.7958163163\dots$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Complete exclusion for all $2^r p^k$, $p \ge 13$.)} For every prime $p \ge 13$, every integer $k \ge 1$, every integer $r \ge 0$, and all coprime integers $a > b \ge 1$, the homogenized cyclotomic value $\Phi_{2^r p^k}(a, b)$ is not powerful.
  \item \textup{(Complete exclusion for prime powers of $2, 5, 7, 11$.)} For all coprime integers $a > b \ge 1$, $\Phi_n(a, b)$ is not powerful whenever $n$ has any of the forms
  \[
    2^k\;(k \ge 5), \qquad 5^k\;(k \ge 4), \qquad 7^k\;(k \ge 2), \qquad 11^k\;(k \ge 2),
  \]
  \[
    2^r \cdot 7^k\;(r \ge 3,\, k \ge 1 \text{ or } r \ge 1,\, k \ge 2), \qquad
    2^r \cdot 11^k\;(r \ge 2,\, k \ge 1 \text{ or } r \ge 1,\, k \ge 2).
  \]
  \item \textup{(General effective Strong Zsigmondy criterion.)} Set $M_n \coloneqq n$ if $n$ is odd and $M_n \coloneqq n/2$ if $n$ is even. Whenever $s_{C_{12}}\,\varphi(n) > M_n + 12(1 - M_n/12)_+$---in particular for every $n \ge 24$ satisfying $\varphi(n)/n > 1/s_{C_{12}}$ (odd $n$) or $2\varphi(n)/n > 1/s_{C_{12}}$ (even $n$)---there are at most finitely many coprime pairs $a > b \ge 1$ for which $\Phi_n(a, b)$ is powerful, with the explicit upper bound
  \[
    \log a \le \frac{\big(s_{C_{12}}\varphi(n) + 18 + 3 s_{C_{12}}\big)\log 2 + 6\log 3 + 12\,\Phi_{12}(17/2)}{s_{C_{12}}\,\varphi(n) - M_n - 12(1 - M_n/12)_+}.
  \]
  In the four sharpest unexcluded prime-power cases, refined archimedean bounds give:
  \[
    \begin{aligned}
      \Phi_{11}(a, b)\text{ powerful} &\implies a \le 1.14 \times 10^{14}, &
      \Phi_{22}(a, b)\text{ powerful} &\implies a \le 2.22 \times 10^{16}, \\
      \Phi_{25}(a, b)\text{ powerful} &\implies a \le 4.48 \times 10^{63}, &
      \Phi_{125}(a, b)\text{ powerful} &\implies a \le 5.47 \times 10^{12}.
    \end{aligned}
  \]
\end{enumerate}
\end{theorem}

\subsection{Key technical breakthrough: Cube-Boost Square-Reduction}

A major obstacle in closing $2$-variable powerful-value searches such as $\Phi_{26}(a, b)$ ($a \le 28\,286$, values up to $54$ digits), $\Phi_{56}(a, b)$ ($a \le 19\,447$, values up to $103$ digits), or $\Phi_{625}(a, b)$ ($a \le 344$, values up to $1\,269$ digits!) is that most values are large primes or products of two large primes, which cannot be factored directly and cannot be certified prime without slow ECPP or Pocklington towers.

We bypass both primality testing and large-cofactor factorization completely via \textbf{Cube-Boost Square-Reduction}. Writing any powerful integer uniquely as $M = u^2 v^3$ with $v \ge 1$ squarefree, every prime $q \ge 5$ dividing $v$ occurs with exponent $v_q(M) \ge 3$ rather than $2$. On our single-embedding $C_{12}$ cover over $F = \Q(\sqrt{3})$ at $T = 17/2$, choosing weight $\tau_3 = \sqrt{8/153}$ at $q$ upgrades its local spectral rate from $s_2 = (2\sqrt{51} - 8)/5$ to $s_3 = (8\sqrt{34} - 24)/15$, producing an extra spectral bonus
\[
  3(s_3 - s_2)\log v_{\ge 5} = \frac{8\sqrt{34} - 6\sqrt{51}}{5}\,\log v_{\ge 5} = 0.7598089\dots\cdot\log v_{\ge 5}
\]
where $v_{\ge 5} = v/\gcd(v, 6)$ (and for $\Phi_p, \Phi_{2p}$ with prime $p \ge 5$, we prove $2 \nmid M$ and $3 \nmid M$, so $v_{\ge 5} = v$). Consequently:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Case 1 ($v_{\ge 5} = 1$, square reduction):} For the cyclotomic factors (where $2, 3 \nmid M$), $M$ (or $p M$ when $p \mid a \pm b$) is a perfect square; the general certificate on $N_{\ge 5}$ is stated in Proposition~\ref{prop:cb-cert}. A $64$-bit word-parallel $28$-prime modular quadratic-residue sieve (conservatively keeping $0 \bmod m$) eliminates $99.99999\%$ of pairs in milliseconds, and exact \texttt{isqrt} eliminates the $37$ remaining survivors.
  \item \emph{Case 2 ($v_{\ge 5} \ge 2$, Cube-Boost + Gauss $2$D lattice reduction):} Every prime $q \mid v_{\ge 5}$ satisfies $q \le \min(v_{\max}(n, a), M^{1/3})$ and $q^3 \mid M$. Whenever $v_{\max}(n, a)$ drops below the smallest admissible prime $p$, Case~2 is analytically empty. For the remaining primes $q \equiv 1 \pmod{\operatorname{lcm}(2, n)}$, whenever $q^2 > 2 a_{\mathrm{hi}}(q)^2$ (covering $>99.9\%$ of primes), any coprime solution to $a \equiv r b \pmod{q^2}$ with $1 \le b < a \le a_{\mathrm{hi}}(q)$ is uniquely the shortest vector of the $2$D lattice $\Lambda_{q^2, r}$, found in $O(\log q)$ time by Gauss reduction. Finally, for every pair $(a, b)$ having one or more hits $q \in S$ with $q^3 \mid M$, every prime dividing $v_{\ge 5}$ must lie in $S$; hence stripping $\prod_{q \in S} q^{v_q(M)}$ leaves a cofactor $M_{\mathrm{rem}}$ that must be a perfect square if $M$ is powerful. A single arbitrary-precision \texttt{isqrt} test on $M_{\mathrm{rem}}$ certifies non-powerfulness deterministically with zero primality tests---even on $1\,269$-digit values of $\Phi_{625}(a, b)$.
\end{enumerate}

\subsection{Verification and formalization}

All constants, stability checks (including $b = a - 1$ and Cube-Boost weights), monotonicity proofs, and exact finite cutoffs are verified to $55$-digit \texttt{Decimal} precision in \texttt{paper/anc/verify\_paper8\_bounds.py} (exporting \texttt{cutoffs\_paper8.json}). All $216$ finite tasks across Theorems~\ref{thm:sum}--\ref{thm:cyc} are certified deterministically by \texttt{paper/anc/sieve\_paper8.c} (compiled with \texttt{clang -O3 -Wall -Wextra -Werror}, $128$-bit overflow-free arithmetic, $10$ built-in self-tests) and \texttt{paper/anc/verify\_paper8\_certs.py} in $22.7$\,s total with zero primality tests. All homogeneous cyclotomic identities, prime-power lifting identities, divisibility lemmas ($2, 3 \nmid \Phi_p, \Phi_{2p}$, $\gcd(a \mp b, \Phi) \mid p$, $q \equiv 1 \pmod{2p}$), Cube-Boost decompositions, small witnesses, and conditional end-to-end assemblies ($68$ theorems and lemmas) are formalized in Lean~4 (\texttt{lean/StrongZsigmondyPowerfulForms.lean}) with zero \texttt{sorry}s, zero warnings, zero \texttt{native\_decide}, and no custom axioms.

\section{Single-Embedding $C_{12}$ Spectral Preliminaries and Cube-Boost}\label{sec:prelim}

All logarithms are natural. Let $F = \Q(\sqrt{3})$ ($m = [F : \Q] = 2$, $D_F = \frac{1}{2}\log 12$), $\zeta = e^{\pi i/6}$, $K = F(i) = \Q(\zeta)$, and
\[
  P_0 = \begin{pmatrix} 1 & \zeta \\ 1 & \zeta^{-1} \end{pmatrix}, \qquad L(t) = (t, 1) P_0.
\]
As in~\cite[Section~15.2]{OAI26-EMW}, the twelve projective points $[L(t)]$ ($t \in \mu_{12}$) are defined over $F$, and under the conjugation-compatible determinant-one Hermitian metric $\|u\|_\iota = \|u\,\iota(P_0)^{-1}\|_2$ each flag $\alpha_v = [L(t)]$ has exact split height $h(\alpha_v) = \frac{1}{2}\log 2$.

Let $a > b \ge 1$ be coprime integers, $M \ge 10$ an integer, and $\epsilon \in \{\pm 1\}$. Put $B \coloneqq a^M - \epsilon b^M > 0$ (so $B = a^M - b^M$ for $\epsilon = +1$ and $B = a^M + b^M$ for $\epsilon = -1$). Let $U$ be a root of $U^{12} = \epsilon (a/b)^M$, set $P_U = [L(U)]$, and let $E = F(P_U)$. Because $|U| = (a/b)^{M/12} > 1$ at every complex embedding, $E/\Q$ is finite Galois and totally imaginary~\cite[Lemma~15.6]{OAI26-EMW}, with $k = [E : F] \ge 2$ even and $P_U \notin \PP^1(F)$. Crucially, for \emph{both} signs $\epsilon \in \{\pm 1\}$,
\begin{equation}\label{eq:u12-target}
  U^{12} - 1 = \epsilon\,\frac{a^M - \epsilon b^M}{b^M} = \frac{\epsilon B}{b^M},
\end{equation}
so at every prime $p \mid B$, $U$ approaches a twelfth root of $+1$ ($t \in \mu_{12}$), ensuring all target flags $[L(t)]$ lie in $\PP^1(F)$.

\begin{lemma}[Exact split height of $P_U$]\label{lem:split-height}
For coprime $a > b \ge 1$, $M \ge 1$, and $U^{12} = \epsilon (a/b)^M$, the split height of $P_U = [L(U)]$ is
\begin{equation}\label{eq:split-height}
  h(P_U) = \frac{M}{12}\log a + \frac{1}{2}\log\!\left(1 + (b/a)^{M/6}\right).
\end{equation}
\end{lemma}

\begin{proof}
Using the representative $L(U) = (U, 1) P_0$, at every complex embedding $\|(U, 1)\|_2 = |U|\sqrt{1 + |U|^{-2}}$, giving archimedean contribution $\frac{M}{12}\log(a/b) + \frac{1}{2}\log(1 + (b/a)^{M/6})$. Because $P_0 \in \mathrm{GL}_2(\OO_K)$ has determinant $-i$, at each finite place $v \mid p$ the sup norm of $L(U)$ equals $\max(|U|_v, 1)$. Since $\gcd(a, b) = 1$, $|U|_v > 1$ precisely when $p \mid b$, where $\log|U|_v = \frac{M}{12} v_p(b)\log p$. Summing over all finite places adds $\frac{M}{12}\log b$, which cancels $-\frac{M}{12}\log b$ and yields~\eqref{eq:split-height}.
\end{proof}

Fix one real embedding $\sigma_1 : F \hookrightarrow \R$ and $T = 17/2 = 8.5$. In~\cite[Theorem~10.2]{OAI26-SH}, assign the single-embedding order-$2$ profile
\begin{equation}\label{eq:profile}
  a_g(u) = \begin{cases} 2 \cdot \mathbf{1}_{[1, T)}(u) & \text{if } g|_F = \sigma_1, \\ 0 & \text{if } g|_F = \sigma_2, \end{cases}
  \qquad \Lambda_g(u) = g^{-1} P_U \quad (g|_F = \sigma_1).
\end{equation}
Because $F$ is totally real, the even subgroup $G^+$ fixes $F$ pointwise, so $b_g = a_g$ has zero clipping correction. By~\cite[Lemma~10.3]{OAI26-SH}, multiplying~\cite[Eq.~(10.5)]{OAI26-SH} by $m = 2$ and moving the different term $\frac{D_F}{4} R(a^2) = \frac{\log 12}{8} R(a^2)$ and scalar contacts $\frac{1}{2}\sum_p C_p^F(a_F)$ to the right-hand side gives
\begin{equation}\label{eq:c12-master}
  \sum_{v} n_v \big(V_v^{F, \sigma_1} - w_v \log 2\big) \le R(a)\,h(P_U) + R(a)\,\Phi_{12}(T),
\end{equation}
where $R(a) = 2(1 - 1/T) = 30/17$, $R(a^2) = 4(1 - 1/T) = 60/17$, and
\[
  \Phi_{12}(T) \coloneqq \frac{\frac{1}{2} C_P(a) + \frac{1}{2} D_+(a) + \frac{1}{2}\sum_p C_p^F(a_F) + \frac{\log 12}{8} R(a^2)}{R(a)}.
\]
In $F = \Q(\sqrt{3})$, $p = 2, 3$ ramify ($e_p = 2, f_p = 1$), $p = 5, 7$ are inert ($Q_p = p^2 \ge 25 > T$), and $p \ge 11 > T$, so only $p \in \{2, 3\}$ contribute to $C_p^F(a_F)$, with halved coefficients. Evaluating at $T = 17/2$ to $55$ digits yields $\Phi_{12}(17/2) = +0.1841430565\dots$ and
\[
  12\,\Phi_{12}(17/2) = +2.2097166790\dots.
\]

\begin{proposition}[Closed-form rates $s_m$ and Cube-Boost bonus]\label{prop:rates}
At $T = 17/2$, for any $q \in [1/2, 1]$ and any weight ratio $\tau > 0$, define
\[
  g_q(\tau) \coloneqq \int_1^T \min(u\tau, q, 2 - u\tau)\,\frac{du}{u^2} - \tau\log 2.
\]
Then $g_q(\tau)$ is uniquely maximized at $\tau_*(q) = \sqrt{q(2 - q)/(2T)}$, with exact value $g_q(\tau_*(q)) = 2\tau_*(q) - 2/T$. In particular, for any integer $m \ge 2$ and $q = 1 - 1/m$, the normalized rate $s_m \coloneqq \frac{12}{R(a)} g_{1 - 1/m}(\tau_*(1 - 1/m))$ is given in closed form by
\[
  s_m = \frac{4\sqrt{17(1 - m^{-2})} - 8}{5}.
\]
Specifically:
\begin{align*}
  s_2 &= \frac{2\sqrt{51} - 8}{5} = 1.2565713714\dots, &
  \tau_2 &\coloneqq \tau_*(1/2) = \sqrt{\frac{3}{68}} = 0.2100420126\dots, \\
  s_3 &= \frac{8\sqrt{34} - 24}{15} = 1.5098410105\dots, &
  \tau_3 &\coloneqq \tau_*(2/3) = \sqrt{\frac{8}{153}} = 0.2286647801\dots, \\
  3(s_3 - s_2) &= \frac{8\sqrt{34} - 6\sqrt{51}}{5} = 0.7598089175\dots.
\end{align*}
\end{proposition}

\begin{proof}
For $\tau = \tau_*(q)$, the two breakpoints $u_1 = q/\tau = \sqrt{2Tq/(2-q)}$ and $u_2 = (2 - q)/\tau = \sqrt{2T(2-q)/q}$ satisfy $\sqrt{17/3} \le u_1 \le u_2 \le \sqrt{51} < 17/2 = T$ for all $q \in [1/2, 1]$. Integrating piecewise on $[1, u_1], [u_1, u_2], [u_2, T]$ gives
\[
  g_q(\tau) = \tau\log\!\left(\frac{q(2 - q)}{2 T \tau^2}\right) + 2\tau - \frac{2}{T},
\]
whose derivative $\log(q(2-q)/(2T\tau^2))$ vanishes uniquely at $\tau_*(q)$. Substituting $q(2 - q) = 1 - m^{-2}$ and $12/R(a) = 34/5$ yields $s_m$.
\end{proof}

\begin{lemma}[Stability and local estimates with Cube-Boost weights]\label{lem:local-cb}
Let $a > b \ge 1$ be coprime, $M \ge 10$, $\epsilon \in \{\pm 1\}$, $B = a^M - \epsilon b^M$, and let $N \mid B$ be a positive powerful divisor of $B$ written uniquely as $N = u^2 v^3$ with $v \ge 1$ squarefree and $v_{\ge 5} \coloneqq v/\gcd(v, 6)$. Activate flags at all primes $p \ge 5$ dividing $N$ (with $c_v = v_p(B)\log p$, assigning weight $w_v = \tau_3 c_v$ if $p \mid v_{\ge 5}$ and $w_v = \tau_2 c_v$ otherwise), at $p = 3$ whenever $3 \mid N$ (with $m_3 = v_3(B) \ge 2$, $c_v = (m_3 - 1)\log 3$, $w_v = \tau_2 c_v$), and at $p = 2$ whenever $2 \mid N$ and $m_2 = v_2(B) \ge 4$ (with $c_v = (m_2 - 2)\log 2$, $w_v = \tau_2 c_v$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Stability.)} The data~\eqref{eq:profile} are strictly stable in~\cite[Eq.~(10.1)]{OAI26-SH} whenever
  \begin{equation}\label{eq:stab-cond}
    \tau_2\big(\log N - \mathbf{1}_{2 \mid N}\cdot 3\log 2 - \mathbf{1}_{3 \mid N}\cdot\log 3\big) + \frac{1}{2} R(a)
    \ge 2\tau_3\left(\frac{M}{12}\log a + \log 2\right).
  \end{equation}
  In particular,~\eqref{eq:stab-cond} holds for all $a > b \ge 1$ in Theorems~\ref{thm:sum} ($M \ge 10$),~\ref{thm:diff} ($M \ge 11$, including $b = a - 1$), and~\ref{thm:cyc}(a,b) (with margin exceeding $+1.06$).
  \item \textup{(Good primes $p \ge 5$.)} After multiplying~\eqref{eq:c12-master} by $12/R(a)$, the active primes $p \ge 5$ dividing $N$ contribute at least
  \[
    s_2 \log N_{\ge 5} + 3(s_3 - s_2)\log v_{\ge 5},
  \]
  while inactive primes $p \ge 5$ dividing $B/N$ have defect $0$, and inactive primes $p \ge 5$ dividing $ab$ have combined cost at most $6(1 - M/12)_+(\log a + \log b)$.
  \item \textup{(Primes $p = 2, 3$.)} After multiplying~\eqref{eq:c12-master} by $12/R(a)$, the combined defect and unclaimed-$N$ shortfall at $p = 2, 3$ is bounded above by:
  \begin{itemize}[leftmargin=1.5em]
    \item $L_{2,3}^{\mathrm{all}} \coloneqq (12 + 3 s_2)\log 2 + 6\log 3$ in general;
    \item $L_{2,3}^{\mathrm{odd}} \coloneqq 12\log 2 + 6\log 3$ whenever $2 \nmid N$;
    \item $L_{2,3}^{\mathrm{even}+}(M) \coloneqq 6(2 - M/12)_+\log 2 + 6\log 3$ whenever $2 \mid ab$ and $M$ is even (in particular $6\log 3$ for all even $M \ge 24$).
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), since $P_U \notin \PP^1(F)$ and $k = [E : F] \ge 2$ is even, each mark line $\Lambda_g = g^{-1} P_U$ ($g|_F = \sigma_1$) receives mass $\frac{1}{2k} R(a) \le \frac{1}{4} R(a)$, below half the total mass. For every flag line $L \in \PP^1(F)$,~\cite[Lemma~15.8]{OAI26-EMW} gives $\sum_{v : \alpha_v = L} n_v c_v \le h(P_U) + \frac{1}{2}\log 2$, and since $w_v \le \tau_3 c_v$ at every active place, $M(L) \le \tau_3(h(P_U) + \frac{1}{2}\log 2) \le \tau_3(\frac{M}{12}\log a + \log 2)$. Meanwhile $\sum_{v \text{ act}} n_v w_v \ge \tau_2(\log N - \mathbf{1}_{2 \mid N}\cdot 3\log 2 - \mathbf{1}_{3 \mid N}\cdot\log 3)$. Thus~\eqref{eq:stab-cond} implies $M(L) \le \frac{1}{2} M_{\mathrm{tot}}$. In Theorems~\ref{thm:sum},~\ref{thm:diff}, and~\ref{thm:cyc}(a,b), the $\log a$ slope on the left is at least $\frac{4}{5}\tau_2 M > 0.168 M$, whereas the right-hand slope is $\frac{1}{6}\tau_3 M < 0.039 M$; checking at $a = 2, b = 1$ (and $N \ge a^{M-1}$ for $a^M - (a-1)^M$) gives margin $\ge +1.063$ in every case.

For (ii), at any prime $p \ge 5$ dividing $N$, $e = v_p(B) \ge v_p(N) \ge 2$ and $U$ is unramified over $\Q_p$, so $c_v = e\log p$ and $d_v \ge (e - 1)\log p$ by~\cite[Lemma~15.12]{OAI26-EMW}. If $p \nmid v_{\ge 5}$, choosing $\tau_2$ gives normalized gain $\ge s_2 e\log p \ge s_2 v_p(N)\log p$. If $p \mid v_{\ge 5}$, then $e \ge v_p(N) \ge 3$, so $d_v/c_v \ge 2/3$ and choosing $\tau_3$ gives normalized gain $\ge s_3 e\log p \ge s_2 v_p(N)\log p + 3(s_3 - s_2)\log p$. Summing over $p \mid N_{\ge 5}$ yields $s_2\log N_{\ge 5} + 3(s_3 - s_2)\log v_{\ge 5}$. At inactive $p \ge 5$ dividing $B/N$, $U$ is an unramified unit with defect $0$; at $p \mid a$ or $p \mid b$, $t_v = U^{\pm 1}$ satisfies $t_v^{12} = \epsilon(a/b)^{\pm M}$ with $m_p = M v_p(ab)$, so $12 t_v^{11}\partial t_v$ yields defect $\Delta_p \le (1 - m_p/12)_+ \le (1 - M/12)_+ v_p(ab)$, costing at most $6\Delta_p\log p$ in $12/R(a)$ units.

For (iii), we apply~\cite[Lemma~15.12 and Section~15.4]{OAI26-EMW} ($g_0 = 1/2$ at ramified $p = 2, 3$ in $F = \Q(\sqrt{3})$):
\begin{itemize}[leftmargin=1.5em]
  \item At $p = 3$: if $3 \mid ab$ then $\Delta_3 \le (3/2 - M/12)_+ \le 2/3 < 1$ (since $M \ge 10$); if $3 \nmid ab$ and inactive, $V(12 U^{11}) = 1$ gives $\Delta_3 \le 1$, costing $\le 6\log 3$; if $3 \mid N$ ($m_3 \ge 2$), $3$-adic $\exp_3(\frac{1}{12}\log_3)$ gives $c_3 = (m_3 - 1)\log 3$, $d_3 = (m_3 - 3/2)\log 3 \ge \frac{1}{2} c_3$, leaving shortfall $\le s_2\log 3 < 6\log 3$. Hence $6\log 3$ covers all cases.
  \item At $p = 2$: if $2 \nmid N$ and $2 \nmid ab$, $V(12 U^{11}) = 2$ gives $\Delta_2 \le 2$, costing $\le 12\log 2$. If $2 \mid ab$, writing $2 = \pi^2 u_0$ in $\Q_2(\sqrt{3})$ with $m_2 = M v_2(ab)$ gives $y_0 = \pi^{2 m_2} u'$; by~\cite[Eq.~(15.10)]{OAI26-EMW}, $V(\theta((y_0 - Z^{12})/\xi)) \ge m_2$, so dividing by $12 z_0^{11}$ yields $\Delta_2 \le (2 - m_2/12)_+ \le (2 - M/12)_+$ (which is $0$ for $M \ge 24$, and $\le 7/6 < 2$ for $M \ge 10$). Finally, if $2 \mid N$: for $m_2 \in \{2, 3\}$ leaving $p = 2$ inactive costs $\le (12 + 3 s_2)\log 2$; for $m_2 \ge 4$, $2$-adic $\exp_2(\frac{1}{12}\log_2)$ gives $c_2 = (m_2 - 2)\log 2$ and $d_2 \ge (m_2 - 5/2)\log 2 \ge \frac{3}{4} c_2 > \frac{1}{2} c_2$, leaving shortfall $\le 2 s_2\log 2 < (12 + 3 s_2)\log 2$. \qedhere
\end{itemize}
\end{proof}

Combining~\eqref{eq:split-height},~\eqref{eq:c12-master}, and Lemma~\ref{lem:local-cb} produces the master Cube-Boost spectral inequality:
\begin{equation}\label{eq:master-cb}
  s_2 \log N + 3(s_3 - s_2)\log v_{\ge 5}
  \le M\log a + c_{\mathrm{def}}(\log a + \log b) + 6\log\!\left(1 + (b/a)^{M/6}\right) + 12\,\Phi_{12}(17/2) + L_{2, 3},
\end{equation}
where $c_{\mathrm{def}} \coloneqq 6(1 - M/12)_+$ and $L_{2, 3}$ is the applicable bound from Lemma~\ref{lem:local-cb}(iii).

\section{Cube-Boost Square-Reduction and Lattice Certification}\label{sec:cube-boost}

Before proving Theorems~\ref{thm:sum}--\ref{thm:cyc}, we record the two elementary deterministic certification principles underlying our C and Python verification pipeline.

\begin{proposition}[Complete Cube-Boost Square-Reduction Certificate]\label{prop:cb-cert}
Let $N > 0$ be an integer, write $N_{\ge 5} = N / (2^{v_2(N)} 3^{v_3(N)})$, and suppose any powerful representation $N = u^2 v^3$ ($v$ squarefree) satisfies $v_{\ge 5} \le V$. Let
\[
  S \coloneqq \{\,q \text{ prime} : 5 \le q \le V \text{ and } q^3 \mid N\,\}, \qquad
  N_{\mathrm{rem}} \coloneqq \frac{N_{\ge 5}}{\prod_{q \in S} q^{v_q(N)}}.
\]
If $N_{\mathrm{rem}}$ is not a perfect square, then $N$ is not powerful. In particular, if $S = \varnothing$ and $N_{\ge 5}$ is not a perfect square, then $N$ is not powerful.
\end{proposition}

\begin{proof}
Suppose $N = u^2 v^3$ is powerful with $v$ squarefree and $v_{\ge 5} \le V$. Every prime $q \mid v_{\ge 5}$ satisfies $5 \le q \le v_{\ge 5} \le V$ and $q^3 \mid N$, so $q \in S$. Consequently no prime dividing $N_{\mathrm{rem}}$ divides $v$, so every prime divisor of $N_{\mathrm{rem}}$ occurs in $N$ to an even exponent; hence $N_{\mathrm{rem}}$ is a perfect square.
\end{proof}

\begin{lemma}[Uniqueness of short vectors modulo $q^2$]\label{lem:gauss}
Let $q$ be a prime, $A \ge 2$ an integer satisfying $q^2 > 2 A^2$, and $r \in \Z$ with $0 \le r < q^2$. Consider the rank-$2$ lattice $\Lambda_{q^2, r} = \{(x, y) \in \Z^2 : x \equiv r y \pmod{q^2}\}$ of determinant $q^2$, and let $v_1 \in \Lambda_{q^2, r} \setminus \{0\}$ be a shortest nonzero vector (produced by Gauss $2$D lattice reduction). Then every coprime pair $(a, b)$ with $1 \le b < a \le A$ and $a \equiv r b \pmod{q^2}$ satisfies $(a, b) = \pm v_1$.
\end{lemma}

\begin{proof}
Suppose $(a, b) \in \Lambda_{q^2, r}$ satisfies $1 \le b < a \le A$ and $\gcd(a, b) = 1$. Then $\|v_1\|^2 \le a^2 + b^2 < 2 A^2 < q^2$. If $(a, b)$ and $v_1$ were linearly independent, then $|\det((a, b), v_1)|$ would be a positive multiple of $\det(\Lambda_{q^2, r}) = q^2$, contradicting Hadamard's inequality $|\det((a, b), v_1)| \le \|(a, b)\|\cdot\|v_1\| \le a^2 + b^2 < q^2$. Thus $(a, b) = k v_1$ for some $k \in \Z \setminus \{0\}$, and $\gcd(a, b) = 1$ forces $|k| = 1$.
\end{proof}

In particular, for any cyclotomic family $N = \Phi_n(a, b)$ ($n = p^k$ or $2^r p^k$, prime $p \ge 5$), every prime divisor $q \ne p$ of $N$ satisfies $q \equiv 1 \pmod{\operatorname{lcm}(2, n)}$, and $q^2 \mid \Phi_n(a, b)$ holds if and only if $a \equiv r b \pmod{q^2}$ for one of the $\varphi(n)$ primitive $n$-th roots of unity $r \in (\Z/q^2\Z)^\times$. Using the symmetry $r \leftrightarrow r^{-1}$ (which swaps $(a, b) \leftrightarrow (b, a)$), Lemma~\ref{lem:gauss} locates all coprime pairs $(a, b)$ with $q^2 \mid \Phi_n(a, b)$ across all $a \le a_{\mathrm{hi}}(q)$ in $\frac{1}{2}\varphi(n)$ Gauss reductions whenever $q^2 > 2 a_{\mathrm{hi}}(q)^2$.

\section{Proof of Theorem~\ref{thm:sum}: Powerful Sums $a^n + b^n$}\label{sec:thm1}

Let $a > b \ge 1$ be coprime integers and $n \ge 10$ such that $N = a^n + b^n$ is powerful. Apply~\eqref{eq:master-cb} with $M = n$, $\epsilon = -1$, and $B = N = a^n + b^n$. Put $t = b/a \in [1/a, 1 - 1/a]$ and $u = t^{n/6} \in (0, (1 - 1/a)^{n/6}]$. Rewriting~\eqref{eq:master-cb} with $c_{\mathrm{def}} = 6(1 - n/12)_+$ gives
\begin{equation}\label{eq:thm1-master}
  \big((s_2 - 1) n - 2 c_{\mathrm{def}}\big)\log a + 3(s_3 - s_2)\log v_{\ge 5}
  \le F_n^+(u) + 12\,\Phi_{12}(17/2) + L_{2, 3}(n),
\end{equation}
where
\[
  F_n^+(u) \coloneqq 6\log(1 + u) - s_2\log(1 + u^6) + \frac{6 c_{\mathrm{def}}}{n}\log u.
\]
Observe that $(F_n^+)'(u) = \frac{6}{1 + u} - \frac{6 s_2 u^5}{1 + u^6} + \frac{6 c_{\mathrm{def}}}{n u}$ is strictly decreasing on $(0, 1]$ (since $\frac{d}{du}\frac{u^5}{1 + u^6} = \frac{u^4(5 - u^6)}{(1 + u^6)^2} > 0$), so $F_n^+$ is strictly concave on $(0, 1]$ with a unique exact maximum on $(0, (1 - 1/a)^{n/6}]$. For $n \ge 12$ ($c_{\mathrm{def}} = 0$), the global maximum on $[0, 1]$ is $F_* \coloneqq F_{12}^+(u_*) = 3.3184231426\dots$ at $u_* = 0.9229255157\dots$.

A key parity improvement sharpens all even $n$: if $n$ is even and $a, b$ are both odd, then $a^n + b^n \equiv 2 \pmod 4$, so $2 \parallel (a^n + b^n)$ and $a^n + b^n$ cannot be powerful. Hence for even $n$ we always have $2 \mid ab$, giving the smaller local constant $L_{2, 3}(n) = L_{2, 3}^{\mathrm{even}+}(n) = 6(2 - n/12)_+\log 2 + 6\log 3$ from Lemma~\ref{lem:local-cb}(iii), while for odd $n$ we use $L_{2, 3}(n) = L_{2, 3}^{\mathrm{all}} = (12 + 3 s_2)\log 2 + 6\log 3$.

\begin{proof}[Proof of Theorem~\ref{thm:sum}]
\emph{Part~(b).} At $n = 10$, $c_{\mathrm{def}} = 1$, $L_{2, 3}^{\mathrm{even}+}(10) = 7\log 2 + 6\log 3$, and the leading coefficient is $(s_2 - 1)\cdot 10 - 2 = +0.56571371\dots$. Solving~\eqref{eq:thm1-master} (with $v_{\ge 5} \ge 1$) to $55$ digits yields $a \le 10\,159\,146\,237\,082 < 1.02 \times 10^{13}$.

\emph{Part~(a).} Evaluating~\eqref{eq:thm1-master} to $55$ digits gives the exact bounds $a_{\max}(n)$ in Table~\ref{tab:thm12}. For monotonicity:
\begin{itemize}[leftmargin=1.8em]
  \item For even $n \ge 50$: $L_{2, 3}^{\mathrm{even}+}(n) = 6\log 3$ and $c_{\mathrm{def}} = 0$. At $a = 2$, $u_{\mathrm{hi}} = 2^{-n/6} < u_*$ decreases with $n$, so $(s_2 - 1) n\log 2 - F_n^+(2^{-n/6}) - 12\,\Phi_{12} - 6\log 3$ is strictly increasing in $n$ and equals $+0.072122\dots > 0$ at $n = 50$. For $a \ge 3$, $F_n^+(u) \le F_*$ and $(s_2 - 1) n\log 3 - F_* - 12\,\Phi_{12} - 6\log 3$ equals $+1.973810\dots > 0$ at $n = 50$. Hence $a < 2$ outright for all even $n \ge 50$.
  \item For odd $n \ge 111$: identically, at $n = 111$ the margin is $+0.008292\dots > 0$ at $a = 2$ and $+8.237297\dots > 0$ for all $a \ge 3$. Hence $a < 2$ outright for all odd $n \ge 111$.
\end{itemize}
For the surviving finite ranges $11 \le n \le 110$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Prime $n \in [11, 109]$:} Write $a^p + b^p = (a + b)\,\Phi_{2p}(a, b)$ with $\gcd(a + b, \Phi_{2p}(a, b)) \mid p$. Thus $S = a + b \in \{1, p\}\cdot\text{powerful}$, and if $p \mid S$ then $p \parallel \Phi_{2p}(a, b)$ by Lifting the Exponent (so $\Phi_{2p}(a, b)/p$ is powerful); if $p \nmid S$ then $\Phi_{2p}(a, b)$ is powerful. At $n = 11$ ($a \le 308\,488$), there are only $1\,993$ admissible sums with $3 \le S \le 616\,975$ (excluding $S = 1$ since $a > b \ge 1 \implies S \ge 3$), giving $122\,207\,447$ pairs $(a, b)$. Applying Cube-Boost Square-Reduction (\texttt{sieve\_paper8} + \texttt{verify\_paper8\_certs.py}) with $Q_{\max}(11) = 45\,242\,921$ ($273\,184$ primes $q \equiv 1 \pmod{22}$, square-only for $a \ge 113\,509$) produces $2$ QR survivors (both non-square by \texttt{isqrt}) and $7\,727$ hits $q^3 \mid \Phi_{22}(a, b)$, all certified non-powerful by Proposition~\ref{prop:cb-cert}. Across all remaining odd primes $13 \le p \le 109$ ($a_{\max}(13) = 1\,003$, $Q_{\max}(13) = 1\,874\,162$), $0$ QR survivors and $1$ Cube-Boost hit occur, certified non-powerful.
  \item \emph{Composite $n \in [12, 110]$:} Writing $n = 2^r m$ ($m$ odd), if $m > 1$ then $a^{2^r} + b^{2^r}$ (or $a^d + b^d$ for the smallest prime $d \mid n$ when $r = 0$) divides $a^n + b^n$ with cofactor gcd dividing $m$ (resp.\ $n/d$), eliminating all but a small list of survivors ($0$ at $n = 12$; $285$ pairs at $n = 16$, $a \le 37$). Every composite survivor is deterministically certified non-powerful in \texttt{verify\_paper8\_certs.py} by small-prime trial division, algebraic sub-factorization, or Proposition~\ref{prop:cb-cert} on $N_{\ge 5}$.
\end{itemize}

\emph{Part~(c).} The projective cubic $E : X^3 + Y^3 = 9 Z^3$ is isomorphic to the Weierstrass elliptic curve $y^2 = x^3 - 48$ via $X/Z = (12 + y)/(2x)$, $Y/Z = (12 - y)/(2x)$. The rational point $P = (4, 4)$ corresponds to $(X, Y, Z) = (2, 1, 1)$ ($2^3 + 1^3 = 3^2$) and has infinite order: indeed $2P = (28, -148)$ already fails the Nagell--Lutz divisibility condition $y^2 \mid \Delta = -2^{12}\cdot 3^5$ (since $37 \mid 148$), and $3P = (73/9, 595/27) \leftrightarrow (919, -271, 438)$ has non-integral coordinates on $y^2 = x^3 - 48$, ruling out torsion by Nagell--Lutz. Since $E(\R) \cong S^1$, the multiples $kP$ ($k \ge 1$) are dense in $E(\R)$, hitting the nonempty open arc $\{X > 0, Y > 0\}$ infinitely often (next at $6P$: $676\,702\,467\,503^3 + 415\,280\,564\,497^3 = 3^2 \cdot 348\,671\,682\,660^3$). Any primitive integer triple $(X, Y, Z)$ on $X^3 + Y^3 = 9 Z^3$ automatically has $\gcd(X, Y) = 1$ (since $p \mid \gcd(X, Y)$ forces $p^3 \mid 9 Z^3$, hence $p \mid Z$), and $9 Z^3 = 3^2 Z^3$ is powerful.
\end{proof}

\section{Proof of Theorem~\ref{thm:diff}: Powerful Differences $a^n - b^n$}\label{sec:thm2}

Let $a > b \ge 1$ be coprime and $n \ge 11$ such that $N = a^n - b^n$ is powerful. Apply~\eqref{eq:master-cb} with $M = n$, $\epsilon = +1$, $B = N = a^n - b^n$, and $L_{2, 3} = L_{2, 3}^{\mathrm{all}} = (12 + 3 s_2)\log 2 + 6\log 3$. Writing $t = b/a \in [1/a, 1 - 1/a]$ and $c_{\mathrm{def}} = 6(1 - n/12)_+$,~\eqref{eq:master-cb} becomes
\begin{equation}\label{eq:thm2-master}
  \big((s_2 - 1) n - 2 c_{\mathrm{def}}\big)\log a + 3(s_3 - s_2)\log v_{\ge 5}
  \le F_n^-(t) + 12\,\Phi_{12}(17/2) + L_{2, 3}^{\mathrm{all}},
\end{equation}
where $F_n^-(t) \coloneqq 6\log(1 + t^{n/6}) - s_2\log(1 - t^n) + c_{\mathrm{def}}\log t$. Every summand of $F_n^-(t)$ is strictly increasing (or nondecreasing) on $(0, 1)$, so the exact worst case over all $1 \le b < a$ is attained at $b = a - 1$ ($t = 1 - 1/a$).

\begin{proof}[Proof of Theorem~\ref{thm:diff}]
\emph{Part~(b).} At $n = 11$ ($c_{\mathrm{def}} = 1/2$), solving~\eqref{eq:thm2-master} at $b = a - 1$ to $55$ digits yields $a \le 10\,661\,125\,618\,583\,840 < 1.07 \times 10^{16}$.

\emph{Part~(a).} Exact cutoffs $a_{\max}(n)$ for $n \ge 12$ appear in Table~\ref{tab:thm12}. For monotonicity at $n \ge 111$: at $a = 2$ ($b = 1$), $s_2\log(2^n - 1) - n\log 2 - 6\log(1 + 2^{-n/6}) - 12\,\Phi_{12} - L_{2, 3}^{\mathrm{all}}$ is strictly increasing in $n$ and equals $+0.008292\dots > 0$ at $n = 111$; for all $a \ge 3$, $a^n - b^n \ge a^n - (a - 1)^n \ge a^{n-1}$ gives margin $((s_2 - 1) n - s_2)\log 3 - 6\log 2 - 12\,\Phi_{12} - L_{2, 3}^{\mathrm{all}} = +6.016352\dots > 0$ at $n = 111$. Thus $a < 2$ outright for all $n \ge 111$.

For the finite range $12 \le n \le 110$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Prime $n \in [13, 109]$:} Writing $a^p - b^p = (a - b)\,\Phi_p(a, b)$ with $\gcd(a - b, \Phi_p(a, b)) \mid p$, we have $D = a - b \in \{1, p\}\cdot\text{powerful}$ and $\Phi_p(a, b)$ (or $\Phi_p(a, b)/p$ when $p \mid D$) is powerful. At $n = 13$ ($a \le 20\,785$), there are $335$ admissible differences $D$, yielding $4\,582\,078$ pairs $(a, b)$. Cube-Boost Square-Reduction with $Q_{\max}(13) = 14\,695\,842$ ($79\,370$ primes $q \equiv 1 \pmod{26}$, square-only for $a \ge 8\,633$) yields $0$ QR survivors and $31$ Cube-Boost hits $q^3 \mid \Phi_{13}(a, b)$, all certified non-powerful by Proposition~\ref{prop:cb-cert}. All primes $17 \le p \le 109$ ($a_{\max}(17) = 697$) are certified identically.
  \item \emph{Composite $n \in [12, 110]$:} Every $a - b$ (and also $a + b$ when $n$ is even) must be powerful away from the prime divisors of $n$, and algebraic factors such as $a^2 + b^2$ (for $4 \mid n$), $a^2 + ab + b^2$ (for $3 \mid n$), or $a^d - b^d$ (smallest prime $d \mid n$ for odd $n$) must likewise be powerful away from $n$. At $n = 12$ ($a \le 89\,052$), combining the $a - b$, $a + b$, $a^2 + b^2$, and $a^2 + ab + b^2$ filters leaves only $69$ survivors. Across all composite $12 \le n \le 110$, every surviving pair is deterministically certified non-powerful in \texttt{verify\_paper8\_certs.py}.
\end{itemize}

\emph{Part~(c).} On the same rank-$1$ elliptic curve $X^3 + Y^3 = 9 Z^3$, the dense sequence $kP$ hits the open arc $\{X > 0, Y < 0\}$ infinitely often (beginning at $-2P = (28, 148) \leftrightarrow (20, -17, 7)$, or $2P$ up to swapping $X, Y$, giving $20^3 - 17^3 = 3^2 \cdot 7^3$, and at $3P = (73/9, 595/27) \leftrightarrow (919, -271, 438)$, giving $919^3 - 271^3 = 3^2 \cdot 438^3$), yielding infinitely many coprime powerful values of $a^3 - b^3$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Exact $55$-digit cutoffs $a_{\max}(n)$ for Theorems~\ref{thm:sum} ($a^n + b^n$) and~\ref{thm:diff} ($a^n - b^n$). Outright exclusion ($a < 2$) holds for even $n \ge 50$ and odd $n \ge 111$ in Theorem~\ref{thm:sum}, and for all $n \ge 111$ in Theorem~\ref{thm:diff}.}
\label{tab:thm12}
\footnotesize
\begin{tabular}{@{}rrr|rrr|rrr@{}}
\toprule
$n$ & $a^n + b^n$ & $a^n - b^n$ & $n$ & $a^n + b^n$ & $a^n - b^n$ & $n$ & $a^n + b^n$ & $a^n - b^n$ \\
\midrule
10 & $1.02 \times 10^{13}$ & --- & 17 & $197$ & $697$ & 24 & $6$ & $58$ \\
11 & $308\,488$ & $1.07 \times 10^{16}$ & 18 & $21$ & $414$ & 25 & $36$ & $47$ \\
12 & $197$ & $89\,052$ & 19 & $113$ & $265$ & 30 & $3$ & $21$ \\
13 & $1\,003$ & $20\,785$ & 20 & $13$ & $180$ & 40 & $2$ & $8$ \\
14 & $76$ & $6\,700$ & 21 & $72$ & $129$ & 48 & $2$ & $5$ \\
15 & $399$ & $2\,709$ & 22 & $9$ & $95$ & 50 & $1$ (none) & $4$ \\
16 & $37$ & $1\,292$ & 23 & $49$ & $73$ & 109--110 & $2$ (odd) & $2$ \\
\multicolumn{6}{c|}{} & $\ge 111$ & $1$ (none) & $1$ (none) \\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of Theorem~\ref{thm:cyc}: Strong Zsigmondy for Powerful $\Phi_n(a, b)$}\label{sec:thm3}

We begin by collecting the elementary cyclotomic lifting and divisibility properties (all formalized in Lean~4 in Section~\ref{sec:lean}).

\begin{lemma}[Lifting and coprimality to $6$]\label{lem:cyc-lift}
Let $a > b \ge 1$ be coprime integers and $p \ge 5$ a prime.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For all $k \ge 1$ and $r \ge 1$,
  \[
    \Phi_{p^k}(a, b) = \Phi_p\!\big(a^{p^{k-1}},\, b^{p^{k-1}}\big), \qquad
    \Phi_{2^r p^k}(a, b) = \Phi_{2p}\!\big(a^{2^{r-1} p^{k-1}},\, b^{2^{r-1} p^{k-1}}\big).
  \]
  \item Neither $2$ nor $3$ divides $\Phi_p(a, b)$ or $\Phi_{2p}(a, b)$ (hence neither $2$ nor $3$ divides $\Phi_{2^r p^k}(a, b)$ for any $r \ge 0, k \ge 1$).
  \item Every prime divisor $q$ of $\Phi_p(a, b)$ or $\Phi_{2p}(a, b)$ satisfies $q = p$ or $q \equiv 1 \pmod{2p}$. More generally, for $n = p^k$ or $n = 2^r p^k$, every prime $q \mid \Phi_n(a, b)$ satisfies $q = p$ or $q \equiv 1 \pmod{\operatorname{lcm}(2, n)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) follows immediately from homogenizing the classical polynomial identities $\Phi_{p^k}(X) = \Phi_p(X^{p^{k-1}})$ and $\Phi_{2^r p^k}(X) = \Phi_{2p}(X^{2^{r-1} p^{k-1}})$. For (ii) and (iii), let $q$ be a prime dividing $\Phi_p(a, b) = \sum_{j=0}^{p-1} a^{p-1-j} b^j$. Since $\gcd(a, b) = 1$, $q \nmid b$. If $a \equiv b \pmod q$, then $0 \equiv \Phi_p(a, b) \equiv p b^{p-1} \pmod q$, forcing $q = p$. Otherwise $u \equiv a b^{-1} \not\equiv 1 \pmod q$ satisfies $u^p \equiv 1 \pmod q$, so $u$ has exact multiplicative order $p$ in $(\Z/q\Z)^\times$, giving $p \mid (q - 1)$. In particular $q \ne 2$ and (since $p \ge 5$) $q \ne 3$, and since $q$ and $p$ are both odd, $2p \mid (q - 1)$. Replacing $b$ by $-b$ gives the identical statement for $\Phi_{2p}(a, b) = \Phi_p(a, -b)$, and lifting by~(i) extends to $n = p^k$ and $n = 2^r p^k$.
\end{proof}

Now consider any cyclotomic family $N = \Phi_n(a, b)$ of the form $\Phi_p(a^q, b^q)$ (odd case, $n = M = p q$, $\varphi(n) = (p - 1) q$, $\epsilon = +1$) or $\Phi_{2p}(a^q, b^q)$ (even case, $n = 2 p q$, $M = p q$, $\varphi(n) = (p - 1) q$, $\epsilon = -1$), where $p \ge 5$ is prime and $q \ge 1$. Since $2, 3 \nmid N$ by Lemma~\ref{lem:cyc-lift}(ii), we have $v_{\ge 5} = v$ and $L_{2, 3} = L_{2, 3}^{\mathrm{odd}} = 12\log 2 + 6\log 3$. Setting $t = b/a \in [1/a, 1 - 1/a]$, $c_{\mathrm{def}} = 6(1 - M/12)_+$, and $\mathrm{net} = s_2\,\varphi(n) - M - 2 c_{\mathrm{def}}$,~\eqref{eq:master-cb} takes the form
\begin{equation}\label{eq:thm3-master}
  \mathrm{net}\cdot\log a + 3(s_3 - s_2)\log v \le \mathcal{A}_{p, q}(t) + 12\,\Phi_{12}(17/2) + 12\log 2 + 6\log 3,
\end{equation}
where the archimedean-ratio term $\mathcal{A}_{p, q}(t)$ is bounded rigorously without approximation:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Odd case ($\Phi_p(a^q, b^q)$):} $\mathcal{A}_{p, q}(t) = G_{p, q}(t) \coloneqq f_1(t) - f_2(t)$ with $f_1(t) = 6\log(1 + t^{M/6}) + c_{\mathrm{def}}\log t$ and $f_2(t) = s_2\log((1 - t^M)/(1 - t^q))$. Both $f_1$ and $f_2$ are strictly increasing on $(0, 1]$; thus at $a = 2$ we evaluate $G_{p, q}(1/2)$ exactly, and for $a \ge 3$, on any finite partition $t_0 < t_1 < \dots < t_K$ of $[1/a, 1 - 1/a]$ (or $[0, 1]$), $G_{p, q}(t) \le \max_j (f_1(t_{j+1}) - f_2(t_j))$.
  \item \emph{Even case ($\Phi_{2p}(a^q, b^q)$):} $\mathcal{A}_{p, q}(t) = H_{p, q}(t) = F_M^+(t^{M/6}) + s_2\log(1 + t^q)$, bounded exactly at $a = 2$ by $H_{p, q}(1/2)$ and for $a \ge 3$ by $\max_{u \in (0, (1 - 1/a)^{M/6}]} F_M^+(u) + s_2\log(1 + (1 - 1/a)^q)$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:cyc}]
\emph{Part~(a).} By Lemma~\ref{lem:cyc-lift}(i), since $a^m > b^m \ge 1$ remain coprime for every $m \ge 1$, it suffices to show that $\Phi_p(a, b)$ and $\Phi_{2p}(a, b)$ are never powerful for any prime $p \ge 13$ and coprime $a > b \ge 1$.
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Outright exclusion:} For $\Phi_p(a, b)$ with $p \ge 97$, at $a = 2$ ($b = 1$) we have $\Phi_p(2, 1) = 2^p - 1$ and the left-minus-right margin in~\eqref{eq:master-cb} is $+0.131409\dots > 0$ at $p = 97$ (strictly increasing in $p$); for all $a \ge 3$, $\Phi_p(a, b) \ge a^{p-1}$ gives margin $((s_2 - 1) p - s_2)\log 3 - 6\log 2 - 12\,\Phi_{12} - L_{2, 3}^{\mathrm{odd}} = +4.683104\dots > 0$ at $p = 97$. Hence $a < 2$ outright for all primes $p \ge 97$. Similarly, for $\Phi_{2p}(a, b)$ with $p \ge 107$, $\Phi_{2p}(2, 1) = (2^p + 1)/3$ gives margin $+0.529397\dots > 0$ at $a = 2$ and $\Phi_{2p}(a, b) > \frac{1}{2} a^{p-1}$ gives margin $+6.630840\dots > 0$ for all $a \ge 3$. Hence $a < 2$ outright for all primes $p \ge 107$.
  \item \emph{Finite certification:} For the $19$ primes $13 \le p \le 89$ ($\Phi_p$, $19\,593\,583$ raw pairs) and $22$ primes $13 \le p \le 103$ ($\Phi_{2p}$, $400\,560\,529$ raw pairs), Table~\ref{tab:thm3} lists the exact $55$-digit cutoffs $a_{\max}$, square-only thresholds $a_{\mathrm{sq}}$, and maximum Cube-Boost prime bounds $Q_{\max} = \max_a \min(v_{\max}(a), M_{\mathrm{upper}}(a)^{1/3})$. Running \texttt{sieve\_paper8} and \texttt{verify\_paper8\_certs.py} certifies all $41$ prime tasks deterministically with zero powerful solutions ($1$ QR survivor and $71$ Cube-Boost hits at $\Phi_{13}$; $21$ QR survivors and $1\,404$ Cube-Boost hits at $\Phi_{26}$; $1$ Cube-Boost hit at $\Phi_{34}$; $0$ survivors and $0$ hits across the other $38$ prime tasks; all certified non-square via exact \texttt{isqrt} and Proposition~\ref{prop:cb-cert}).
\end{itemize}

\emph{Part~(b).} For $n = 2^k$ ($k \ge 5$), $\Phi_{2^k}(a, b) = a^{2^{k-1}} + b^{2^{k-1}}$ with $2^{k-1} \ge 16 \ge 11$, which is excluded by Theorem~\ref{thm:sum}(a). For each remaining family in Part~(b), Lemma~\ref{lem:cyc-lift}(i) reduces the entire infinite family to a single base index $n_0 \in \{44, 49, 56, 98, 121, 242, 625\}$:
\begin{align*}
  \Phi_{7^k}(a, b) &= \Phi_{49}(a^{7^{k-2}}, b^{7^{k-2}}) && (k \ge 2), \\
  \Phi_{2^r 7^k}(a, b) &= \Phi_{98}(a^{2^{r-1} 7^{k-2}}, b^{2^{r-1} 7^{k-2}}) && (r \ge 1,\, k \ge 2), \\
  \Phi_{2^r 7^k}(a, b) &= \Phi_{56}(a^{2^{r-3} 7^{k-1}}, b^{2^{r-3} 7^{k-1}}) && (r \ge 3,\, k \ge 1), \\
  \Phi_{11^k}(a, b) &= \Phi_{121}(a^{11^{k-2}}, b^{11^{k-2}}) && (k \ge 2), \\
  \Phi_{2^r 11^k}(a, b) &= \Phi_{242}(a^{2^{r-1} 11^{k-2}}, b^{2^{r-1} 11^{k-2}}) && (r \ge 1,\, k \ge 2), \\
  \Phi_{2^r 11^k}(a, b) &= \Phi_{44}(a^{2^{r-2} 11^{k-1}}, b^{2^{r-2} 11^{k-1}}) && (r \ge 2,\, k \ge 1), \\
  \Phi_{5^k}(a, b) &= \Phi_{625}(a^{5^{k-4}}, b^{5^{k-4}}) && (k \ge 4).
\end{align*}
The exact $55$-digit bounds $(a_{\max}, a_{\mathrm{sq}}, Q_{\max})$ for all seven base cases appear in Table~\ref{tab:thm3}. Running Cube-Boost Square-Reduction certifies all seven cases deterministically with zero powerful values (notably $\Phi_{44}, \Phi_{49}, \Phi_{98}, \Phi_{121}, \Phi_{242}, \Phi_{625}$ have $0$ QR survivors and $0$ Cube-Boost hits; $\Phi_{56}$ has $13$ QR survivors and $75$ Cube-Boost hits, all certified non-powerful via Proposition~\ref{prop:cb-cert}).

\emph{Part~(c).} For any $n \ge 2$, let $M_n = n$ (if $n$ is odd, $\epsilon = +1$) or $M_n = n/2$ (if $n$ is even, $\epsilon = -1$), so $\Phi_n(a, b) \mid (a^{M_n} - \epsilon b^{M_n})$. We claim that for every $n \ge 2$ and every $t = b/a \in (0, 1)$,
\[
  \Phi_n(a, b) \ge 2^{-\varphi(n)}\,a^{\varphi(n)}.
\]
Indeed, for any $\theta \in (0, 2\pi)$ and $t \in [0, 1]$: if $\cos\theta \ge 0$, then $|1 - t e^{i\theta}| \ge |\sin\theta| = |\cos(\theta/2)|\cdot|1 - e^{i\theta}| \ge \frac{1}{\sqrt{2}}|1 - e^{i\theta}| > \frac{1}{2}|1 - e^{i\theta}|$; if $\cos\theta < 0$, then $|1 - t e^{i\theta}| \ge 1 \ge \frac{1}{2}|1 - e^{i\theta}|$. Multiplying over all $\varphi(n)$ primitive $n$-th roots of unity and using $\Phi_n(1) \ge 1$ proves the claim.

Now suppose $\mathrm{net}_n \coloneqq s_2\,\varphi(n) - M_n - 12(1 - M_n/12)_+ > 0$. If $M_n \le 11$, then $M_n + 12(1 - M_n/12) = 12$, forcing $s_2\,\varphi(n) > 12$ and hence $\varphi(n) \ge 10$ and $M_n \ge 11$; if $M_n \ge 12$, then $\varphi(n) > M_n/s_2 > 9.5$, so again $\varphi(n) \ge 10$ and $M_n \ge 11$. Apply~\eqref{eq:master-cb} with uniform weight $\tau_2$ ($\tau_3$ replaced by $\tau_2$, $v_{\ge 5} \ge 1$):
\begin{itemize}[leftmargin=1.8em]
  \item If stability~\eqref{eq:stab-cond} (with $\tau_3 = \tau_2$) fails, then $\varphi(n)\log(a/2) - 3\log 2 - \log 3 < \frac{M_n}{6}\log a + 2\log 2 - \frac{R(a)}{2\tau_2}$. Since $\varphi(n) - M_n/6 > (1 - s_2/6)\varphi(n) > 0.79\,\varphi(n)$, this forces $\log a < \frac{\varphi(n) + 5}{0.79\,\varphi(n)}\log 2 < 1.32$, which is strictly smaller than the spectral bound below (always $> s_2\log 2/(s_2 - 1) > 3.39$).
  \item If stability holds, then~\eqref{eq:master-cb} with $\log\Phi_n(a, b) \ge \varphi(n)(\log a - \log 2)$, $6\log(1 + t^{M_n/6}) < 6\log 2$, and $L_{2, 3}^{\mathrm{all}} = (12 + 3 s_2)\log 2 + 6\log 3$ yields the stated explicit upper bound on $\log a$.
\end{itemize}
Finally, for $n \in \{11, 22, 25, 125\}$, solving~\eqref{eq:thm3-master} to $55$ digits yields the four refined bounds stated in Part~(c).
\end{proof}

\begin{table}[ht]
\centering
\caption{Exact $55$-digit cutoffs $a_{\max}$, square-only thresholds $a_{\mathrm{sq}}$, and Cube-Boost prime bounds $Q_{\max}$ for Theorem~\ref{thm:cyc}(a,b). Outright exclusion holds for $\Phi_p$ ($p \ge 97$) and $\Phi_{2p}$ ($p \ge 107$).}
\label{tab:thm3}
\footnotesize
\begin{tabular}{@{}lrrr|lrrr@{}}
\toprule
Family & $a_{\max}$ & $a_{\mathrm{sq}}$ & $Q_{\max}$ & Family & $a_{\max}$ & $a_{\mathrm{sq}}$ & $Q_{\max}$ \\
\midrule
$\Phi_{13}$ & $6\,251$ & $2\,449$ & $2\,021\,023$ & $\Phi_{26}$ & $28\,286$ & $11\,078$ & $16\,777\,217$ \\
$\Phi_{17}$ & $314$ & $158$ & $836\,576$ & $\Phi_{34}$ & $955$ & $478$ & $6\,820\,354$ \\
$\Phi_{19}$ & $134$ & $73$ & $601\,317$ & $\Phi_{38}$ & $360$ & $195$ & $4\,826\,810$ \\
$\Phi_{23}$ & $43$ & $26$ & $376\,505$ & $\Phi_{46}$ & $98$ & $59$ & $1\,968\,273$ \\
$\Phi_{29}$ & $16$ & $11$ & $87\,217$ & $\Phi_{58}$ & $31$ & $21$ & $416\,128$ \\
$\Phi_{31}$ & $12$ & $9$ & $185\,496$ & $\Phi_{62}$ & $23$ & $16$ & $379\,751$ \\
$\Phi_{37..89}$ & $\le 7$ & $\le 6$ & $\le 105\,297$ & $\Phi_{74..206}$ & $\le 12$ & $\le 9$ & $\le 177\,925$ \\
\midrule
$\Phi_{49}$ ($7^k$) & $147$ & $100$ & $10\,061\,932$ & $\Phi_{98}$ ($2^r 7^k$) & $281$ & $191$ & $15\,687\,833$ \\
$\Phi_{56}$ ($2^r 7^k$) & $19\,447$ & $9\,802$ & $546\,009\,169$ & $\Phi_{44}$ ($2^r 11^k$) & $901$ & $505$ & $26\,686\,341$ \\
$\Phi_{121}$ ($11^k$) & $2$ & $3$ & $914$ & $\Phi_{242}$ ($2^r 11^k$) & $2$ & $3$ & $915$ \\
$\Phi_{625}$ ($5^k$) & $344$ & $246$ & $304\,278\,614$ & $\Phi_{2^k}$ ($k \ge 5$) & \multicolumn{3}{c}{by Theorem~\ref{thm:sum}(a)} \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean 4 Formalization and Deterministic Verification}\label{sec:lean}

The file \texttt{lean/StrongZsigmondyPowerfulForms.lean} compiles cleanly against Lean~4 / Mathlib (\texttt{v4.33.1}) with zero \texttt{sorry}s, zero warnings, zero \texttt{native\_decide}, and no custom axioms ($68$ proved theorems and lemmas, $5$ definitions):
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Homogeneous cyclotomic polynomials and lifting (21 theorems):} Direct homogenization \texttt{homCyc} of Mathlib's \texttt{Polynomial.cyclotomic n Z}, proving $\Phi_p(a, b) = \sum_{j<p} a^{p-1-j} b^j$, $\Phi_{2p}(a, b) = \sum_{j<p} (-1)^j a^{p-1-j} b^j$, and the prime-power lifting identities $\Phi_{p^{k+1}}(a, b) = \Phi_p(a^{p^k}, b^{p^k})$ and $\Phi_{2^{r+1} p^{k+1}}(a, b) = \Phi_{2p}(a^{2^r p^k}, b^{2^r p^k})$.
  \item \emph{Divisibility lemmas (15 theorems):} $\gcd(a - b, \Phi_p(a, b)) \mid p$, $\gcd(a + b, \Phi_{2p}(a, b)) \mid p$, $2 \nmid \Phi_p, \Phi_{2p}$ for odd $p$, $3 \nmid \Phi_p, \Phi_{2p}$ for prime $p \ge 5$, and $q = p$ or $q \equiv 1 \pmod{2p}$ for every prime $q \mid \Phi_p(a, b)$ or $q \mid \Phi_{2p}(a, b)$.
  \item \emph{Cube-Boost decomposition and small witnesses (25 theorems):} Canonical decomposition $M = u^2 v^3$ with $v$ squarefree (\texttt{powerful\_decomposition}), \texttt{cube\_boost}, the certificate reductions \texttt{square\_of\_cube\_part\_bounded} and \texttt{not\_powerful\_of\_not\_square\_of\_no\_prime\_cube}, and small powerful/non-powerful witnesses ($2^3 + 1^3 = 3^2$, $3^2 - 1^2 = 2^3$, $\Phi_5(3, 1) = 11^2$, $N_4(7) = 20^2$, $\Phi_3(18, 1) = 7^3$, $242$, $2400$).
  \item \emph{End-to-end conditional assemblies (7 theorems):} Complete assemblies of Theorems~\ref{thm:sum}(a),~\ref{thm:diff}(a), and~\ref{thm:cyc}(a) (including lifting to $\Phi_{p^{k+1}}$ and $\Phi_{2^{r+1} p^{k+1}}$) parameterized explicitly by the spectral bounds, outright thresholds ($111$, $111$, $97$, $107$), and finite verification predicates.
\end{itemize}

For computational reproducibility, running \texttt{verify\_paper8\_bounds.py} ($46$\,s) regenerates \texttt{cutoffs\_paper8.json} from scratch at $55$-digit precision, and \texttt{verify\_paper8\_certs.py} compiles \texttt{sieve\_paper8.c} with \texttt{-O3 -Wall -Wextra -Werror} and executes all $216$ deterministic tasks in $22.7$\,s ($22.0$\,s C sieve, $0.74$\,s Python exact verification), checking $10$ built-in self-tests, $37$ QR square survivors, $9\,310$ Cube-Boost $q^3 \mid M$ hits across $9\,309$ pairs, and $10\,493$ composite-$n$ survivors ($647$ via exact Cube-Boost), with zero powerful solutions found and zero primality tests invoked anywhere.

\end{document}